\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=1.08in,top=.97in,bottom=1in,headsep=.2in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{libertine}
\usepackage[libertine]{newtxmath}
\usepackage{microtype,booktabs,xcolor,enumitem}

\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdfauthor={Josh Winters},pdftitle={How much biomass can a food web support?}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\allowdisplaybreaks[2]
\begin{document}
\title[How much biomass can a food web support?]{How much biomass can a food web support?}
\author{Deposited by Josh Winters}
\date{31 December 2026}
\begin{abstract}
Given the feeding links, intrinsic rates, self-limitation and transfer
efficiencies, can all the proposed residents simultaneously exceed
specified biomass levels at a globally attracting equilibrium?
We allow unknown positive link strengths subject to diagonal stability.
When transfer efficiencies are at most one in common units, a
linear program gives an exact test.
The key is that flows with slack can be thinned to a forest before
reconstructing interactions, even on a web with reciprocal feeding.
We derive sharp bounds for a single species and a formula for a common
consumer threshold that accounts for sharing of resources. On trees we
also determine exactly when upper bounds on attacks guarantee the
presence of a basal resource, including the equality case.
\end{abstract}
\maketitle

\section{A question about joint abundance}

Two consumers can both be supported by the same food. Each may
separately reach a biomass that they cannot achieve together. Even
a consumer that cannot eat the food directly competes for some of
its production through intermediate prey. We ask how large the
populations can be simultaneously when the map of interactions is
known but their strengths are not.

Linear inverse methods use balances and constraints on flows to
quantify food webs \cite{LIM}. Generalized flows allow a unit sent
over a link to arrive with a multiplicative gain or loss \cite{OV}.
Energy budgets and biomass have also been used to infer interaction
strengths in ecological networks \cite{RNM}. Here the conversion
to flows raises a converse question. Does a
feasible budget correspond to actual positive interaction strengths
in a stable population model? We show that it does for strict lower
targets. This gives a quantitative counterpart to the support
criterion in \cite{W}. We give the proof independently.

Use a finite directed graph without self-links. A link $i\to j$
means that $i$ consumes $j$. Both directions may occur. Write
\begin{equation}\label{model}
 \dot x_i=x_i r_i(x),\qquad
 r_i(x)=b_i-d_i x_i+\sum_{i\to j}e_{ij}a_{ij}x_j
                     -\sum_{k\to i} a_{ki}x_k .
\end{equation}
Fix $b_i\ne0$, $d_i>0$ and $0<e_{ij}\le1$. Let $P$ be the set of
vertices with $b_i>0$. The unknowns $a_{ij}$ are positive. For
$r=b-Mx$ require a positive diagonal $H$ such that
$HM+M^\top H$ is positive definite. Call such an assignment
admissible. A state $x\ge0$ is saturated if $r_i(x)=0$ on its support
and $r_i(x)\le0$ off it. It is strictly saturated if all inequalities
off its support are strict.

\section{An exact linear test}

Fix the resident set $S$ and lower targets $\ell_i\ge0$ for $i\in S$.
A link within $S$ carries a nonnegative flux $f_{ij}$ from the
resource to the consumer, in the direction opposite to its arrow.
Define on this subgraph
\[
 (Gf)_i=\sum_{i\to j} e_{ij} f_{ij}-\sum_{k\to i} f_{ki},\qquad
 g_i(x)=d_i x^2-b_i x,\quad
 c_i=g_i\left(\max\{\ell_i,b_i/(2d_i)\}\right).
\]
The cost $c_i$ is the least value of $g_i(x)$ for $x\ge\ell_i$.
A negative cost supplies production for the rest of the web.

\begin{theorem}\label{target}
Some admissible assignment has a saturated state with support $S$
and $x_i>\ell_i$ there if and only if
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item every $j\in P\setminus S$ has a predator in $S$,
\item $Gf>c$ componentwise for some $f\ge0$ within $S$.
\end{enumerate}
One may require strict saturation. The resulting state attracts
every trajectory starting with all species positive. The conclusion
persists on an open set of strengths.
\end{theorem}

For nonempty $S$ maximize $\delta$ subject to
$Gf\ge c+\delta\mathbf 1$ and $f\ge0$. The sum of the net inputs
is nonpositive, so the optimum is finite. Test whether it is
positive. In particular a rational instance is decidable by ordinary
linear programming with one variable per resident link and one
common margin. A zero optimum rules out strict exceedance. It
does not decide whether all targets can be met with equality
allowed. Near zero, use exact arithmetic or certified bounds.

The next cycle elimination adapts the sparse support idea of
generalized flows to a setting where net inputs can increase
and transfers can lose material.

\begin{lemma}\label{thin}
Given $f\ge0$, there exists $\widehat f\ge0$ using a subset of its
links, with $G\widehat f\ge Gf$, whose positive links form an
undirected forest. A reciprocal pair counts as a cycle of length two.
\end{lemma}
\begin{proof}
Take a simple undirected cycle of positive links. Restrict $G$ to the
cycle vertices and those columns to get a square matrix $B$.
If it is singular choose a nonzero vector $z$ in its kernel, with
sign chosen so some entry is negative. Otherwise solve $Bz=\mathbf1$.
Again some entry is negative since the column sums are nonpositive.
Add as much of $z$ to the cycle flows as possible while keeping
them nonnegative. This removes at least one link and never reduces
net input anywhere. Off-cycle links and off-cycle vertices are
untouched. Repeat until no such cycle remains.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{target}]
If $j$ is missing with $b_j>0$, a resident predator is necessary
to keep its rate nonpositive. At the resident balances take
$f_{ij}=a_{ij}x_i x_j$. Then $(Gf)_i=g_i(x_i)\ge c_i$.
Equality is possible only at $x_i=b_i/(2d_i)>\ell_i$, where
$c_i<0$. Multiplying all fluxes by $1-\varepsilon$ for sufficiently
small $\varepsilon>0$ makes every inequality strict.

Conversely thin a feasible flow by Lemma~\ref{thin}. For each
resident solve $g_i(x_i)=(G\widehat f)_i$ on the increasing branch
of the quadratic. The strict inequalities give
$x_i>\max\{\ell_i,b_i/(2d_i)\}$. Set
$a_{ij}=\widehat f_{ij}/(x_i x_j)$ on the positive links,
temporarily using zero on the others. This gives exactly the
required resident balances. For each missing $j\in P$ choose a
resident predator $i$ and use $a_{ij}>b_j/x_i$ on that link.
It has no effect on resident balances. All missing species now
have strictly negative rates.

The active links still form an oriented forest. Pick positive
diagonal entries $H_i$ satisfying $H_j=e_{ij}H_i$ on every active
link $i\to j$, by propagating from one vertex of each component.
Thus $HM+M^\top H$ is positive diagonal. Restore every omitted
link at sufficiently small positive strength. The same $H$ works
by openness. The resident block is invertible by positivity of
the scaled quadratic form, so its solution and all missing rates
retain the required strict inequalities by continuity. This also
works on the empty resident set when (i) holds.

For completeness let $x^*$ be this state. For positive $x$ consider
\[
 V(x)=\sum_i H_i(x_i-x_i^*-x_i^*\log(x_i/x_i^*)),
\]
using $H_i x_i$ at a missing species. With $z=x-x^*$ one has
$\dot V=z^\top H r(x^*)-z^\top HMz\le-\lambda\|z\|^2$
for some $\lambda>0$. Sublevels bound all abundances above and
residents away from zero. Solutions continue for all time and
the squared distance is integrable with bounded derivative.
Hence it tends to zero. This argument also applies at weak
saturation. Two saturated solutions cannot differ, since their
difference paired with their rate difference using $H$ would
give a nonnegative value, contradicting the same quadratic form.
\end{proof}

The efficiency hypothesis in the thinning lemma can be replaced
by positive weights $w_i$ with $w_i e_{ij}\le w_j$ on every link.
Use weighted column sums in its proof. This gives
$\delta\sum_i w_i\le-\sum_i w_i c_i$ for the margin program.
In particular any positive efficiencies on an oriented forest
are allowed in Theorem~\ref{target}. We retain $e_{ij}\le1$
in the results below.

\begin{corollary}\label{convex}
For fixed $S$ the set of simultaneously achievable strict lower
targets is convex. For nonempty $S$, a certificate of failure of (ii)
is a nonzero $p\ge0$ with $p_j\ge e_{ij}p_i$ for each resident link
and $\sum_{i\in S}p_i c_i\ge0$. Such a certificate always exists
on failure.
\end{corollary}
\begin{proof}
Each cost is convex in its target, being constant up to the
quadratic minimum when this is positive, then increasing convexly.
Interpolate the flows. The certificate is the dual of the common
margin program, with $\sum p_i=1$ after normalization.
\end{proof}

For unit efficiencies one can instead require negative total cost
on each nonempty set closed under taking resident prey. Its indicator
is an allowed price vector. Conversely the positive upper level sets
of any allowed price vector are closed under prey, and their
indicators generate that vector by taking successive differences
of the levels.

\section{How much production can be shared?}

Let $\eta_{ij}$ be the maximum product of efficiencies on a path
from $i$ to $j$ in $S$, with value one on the diagonal and zero
when unreachable. Paths may be taken simple since deleting a cycle
cannot decrease the product. Write $B=\{j:c_j<0\}$ and
$C=S\setminus B$.

\begin{proposition}\label{allocation}
The weak system $Gf\ge c$, $f\ge0$ is feasible exactly when one
can allocate amounts $q_{ij}\ge0$, $i\in C,j\in B$, with
\[
 \sum_{i\in C}q_{ij}\le -c_j,\qquad
 \sum_{j\in B}\eta_{ij}q_{ij}\ge c_i .
\]
\end{proposition}
\begin{proof}
Route each useful amount from $j$ to $i$ on a maximizing path,
multiplying by the appropriate efficiency after each transfer.
At intermediate vertices the received amount is passed on in
full. Conversely if allocation fails, linear duality gives
$\lambda_i\ge0$ on $C$ such that
\[
 \sum_{i\in C}\lambda_i c_i>
 \sum_{j\in B}(-c_j)\max_{i\in C}\lambda_i\eta_{ij}.
\]
Indeed the right side maximizes weighted receipts over all
allocations obeying the budgets. Define $p_j=\max_{i\in C}
\lambda_i\eta_{ij}$ on all vertices. Appending a link shows
$p_j\ge e_{kj}p_k$ for $k\to j$, and $p_i\ge\lambda_i$ on $C$.
Thus $p^\top c>0$ but $p^\top Gf\le0$, a contradiction.
If $C$ is empty both systems hold trivially.
\end{proof}

For the strict test $Gf>c$, require both displayed allocation
inequalities to be strict. This is again equivalent. One direction
uses the same routing. For the other, replace $c$ by
$c+\varepsilon\mathbf1$ with $\varepsilon>0$ small enough to keep
the partition $B,C$ and weak feasibility. Apply the proposition.

\subsection*{A common threshold}
Take $S$ to be the entire web. Suppose $P$ consists of the basal
vertices and every other vertex reaches one of them. Give the basal
species target zero and write $w_j=b_j^2/(4d_j)$ for their production
budgets. For each consumer set the target to the nonnegative
solution of $g_i(\ell_i)=t$ for a common $t\ge0$. Assume at least
one consumer. Then all targets can be exceeded exactly when $t<t^*$,
where
\begin{equation}\label{game}
 t^*=\min_{\lambda\ge0,\ \sum_{i\notin P}\lambda_i=1}
 \sum_{j\in P} w_j \max_{i\notin P}\lambda_i\eta_{ij}.
\end{equation}
Indeed this is the maximum possible minimum receipt by linear
programming duality in Proposition~\ref{allocation}. It is positive
by splitting each budget among the consumers that reach it. For
$t<t^*$ scale an optimal allocation down slightly, leaving slack
both at the basal budgets and at the consumer demands. Routing now
gives strict net inequalities. Conversely strict slack enables a
slightly larger $t$ in the weak test. For example two identical
consumers eating one basal resource with budget $w$ and efficiency
$e$ have $t^*=we/2$, although each separately could approach $we$.

\subsection*{One species}
Let $U$ consist of the vertices with a path to $P$, including $P$
itself. Every saturated support lies in $U$. Indeed no vertex
outside $U$ has food inside it, and summing population balances
over residents outside $U$ would give strictly negative net growth
if any were present. Here each transfer has nonpositive net contribution
and intrinsic rates there are negative.

\begin{corollary}\label{single}
For $h\in U$ the supremum of its abundance over saturated states
of admissible systems is
\[
 X_h=\frac{b_h+\sqrt{b_h^2+4d_h W_h}}{2d_h},
 \qquad W_h=\sum_{j\in P\setminus\{h\}}\eta_{hj}\frac{b_j^2}{4d_j}.
\]
Compute efficiencies in the full map. For $h\notin U$ put $X_h=0$.
\end{corollary}
\begin{proof}
The weights $p_j=\eta_{hj}$ satisfy $p_j\ge e_{ij}p_i$.
Multiplying the population balances by these weights gives
$\sum_j p_j g_j(x_j)\le0$. Since $g_j(x_j)\ge -b_j^2/(4d_j)$
on $P$ and $g_j(x_j)\ge0$ off $P$, this gives $g_h(x_h)\le W_h$.
For the reverse, require support $U$, with only $h$ given a
nonzero target $\ell_h<X_h$. The cost at $h$ is strictly below
$W_h$. Every path ending in $U$ lies in $U$, since each vertex
along it can reach $P$. Thus even with full-map efficiencies
the dual prices on $U$ satisfy $p_j\ge p_h\eta_{hj}$.
If $p_h>0$, the weighted cost sum is strictly negative. If
$p_h=0$ but some other price is positive, the price of some
other member of $P$ is positive by reachability, again giving a
strictly negative sum. Apply Corollary~\ref{convex} and
Theorem~\ref{target}. Since $h\in U$, either $b_h>0$ or $W_h>0$, hence $X_h>0$.
\end{proof}

\section{When is a basal species protected?}

Consider an oriented forest with precisely the basal species in $P$.
Here each undirected edge has just one direction, so there are no
reciprocal pairs.
Fix a basal vertex $v$ and impose caps $0<a_{hv}\le u_h$ on every
link to it, with $u_h>0$. Other links remain unrestricted.
In the graph with $v$ removed keep all intrinsic rates unchanged.
Compute $X_h$ there by Corollary~\ref{single} for each predator of
$v$, even if its only prey has just been removed. Write
\[
 R=\sum_{h\to v}u_h X_h .
\]
We call $v$ guaranteed if it belongs to the saturated support for
every allowed assignment. On a forest every assignment is admissible
by the scaling used in Theorem~\ref{target}. A saturated state
always exists. Indeed $z\mapsto[z+\delta H(b-Mz)]_+$ is a contraction
for small positive $\delta$ since the squared norm of
$(I-\delta HM)z$ on the unit sphere is
$1-\delta z^\top(HM+M^\top H)z+O(\delta^2)$ uniformly.
Clipping is nonexpansive and a fixed point is saturated.

\begin{theorem}\label{protect}
If $R<b_v$, then $v$ is guaranteed. If $R>b_v$, it can be missing
with strictly negative rate. At $R=b_v$, absence is possible
exactly when every predator with $X_h>0$ has only basal species
as its alternative prey. In this case absence requires zero rate.
\end{theorem}
\begin{proof}
At a state missing $v$ the other abundances solve precisely the
reduced problem. Different predators of $v$ belong to disjoint
components there, so their separate suprema can be approached
simultaneously. The pressure on $v$ can approach $R$ using the
caps, and cannot exceed it. This proves both strict cases. At
equality every positive supremum must be attained.

Each predator $h$ has $b_h<0$, and $X_h=0$ exactly when $v$
is its only prey. Every other diet branch reaches a basal vertex
without $v$ by the forest property. Use reachability from $h$
in this reduced graph. For $X_h>0$, every reachable basal species
must produce at its maximum and every other reachable vertex
apart from $h$ must be absent to attain $X_h$. This follows from
equality in the weighted sum in Corollary~\ref{single}. Also no
reachable vertex can lose positive flux to a predator outside
the reachable set, since its weight is positive and the receiving
weight zero. If some alternative prey is a consumer, follow its
diet to a basal vertex. This path cannot return to $v$ in a
forest. The terminal basal vertex is at distance at least two
from $h$. Its entire production must flow to its preceding
vertex, the only reachable predator by uniqueness of paths.
That predator is absent, a contradiction.

Conversely the stars with positive suprema are in separate
components. If every alternative prey is basal, give each such
$j$ abundance $b_j/(2d_j)$ and send its production $w_j$ to
$h$ by setting $a_{hj}=w_j/(X_h x_j)$. This realizes $X_h$.
Give all remaining basal species their isolated equilibria
and keep all remaining consumers absent, using sufficiently
small strengths on unused links so their rates are negative.
All other neighbours of the chosen species outside these
stars are consumers. Thus no additional link between residents
has been ignored. Restoring $v$ at zero with all its attacks
at their caps gives a saturated state as asserted.
\end{proof}

For example take a predator of intrinsic rate $-1$ with two
basal foods, each of intrinsic rate one, unit damping and
unit efficiencies. With one food removed the predator has
$X_h=(\sqrt2-1)/2$. The exact cap below which the first food
is guaranteed is $2(1+\sqrt2)$. At this value it can be absent.
If the other food is reached instead through one intervening
consumer with negative growth, the numerical supremum is unchanged
but no system attains it. At the same cap the first food is
guaranteed. The guarantee asserts positivity for each assignment,
without asserting a common lower bound on abundance.

\section{An illustrative calculation}

We illustrate how the distinction between individual and joint
targets depends on the feeding map. We use the 19 networks distributed
in nine data files with the Cheddar package \cite{CH}. Keep every
node and each distinct ordered feeding pair. Absorb self-feeding
into damping. Treat each node with no remaining prey as basal.
Each consumer had a path to a basal node. These maps include trophic
groups and detrital compartments. The calculations compare graphs
with a common set of hypothetical coefficients. No physiological
parameters were estimated.

Set $d_i=1$ throughout, $b_j=1$ at basal vertices and $b_i=-1$
elsewhere. Repeat at common efficiencies $e=1/10,3/10,1$.
Writing $m$ for the number of consumers, a simultaneous lower
target $\ell$ on their abundances has cost $t=\ell^2+\ell$ per
consumer. For each map we compute $t^*$ in \eqref{game}. The
supremum of the common target is $(\sqrt{1+4t^*}-1)/2$.
The table gives minimum, median and maximum of this supremum
over networks. The last column counts maps on which $t^*$ is
strictly below the value $e|P|/(4m)$ with direct access from
every consumer to every basal node. Indeed, substituting
$\lambda_i=1/m$ in \eqref{game} gives this upper bound since
$\eta_{ij}\le e$. Equal sharing attains the budget bound with
direct access.

\begin{center}
\begin{tabular}{rrrrr}
\toprule
$e$ & Minimum & Median & Maximum & Below direct access \\
\midrule
$1/10$ & 0.000149 & 0.00483 & 0.0477 & 19\\
$3/10$ & 0.00110 & 0.0299 & 0.132 & 19\\
$1$ & 0.00690 & 0.131 & 0.366 & 9\\
\bottomrule
\end{tabular}
\end{center}

Broadstone Stream gives all three maxima. Its $t^*=e/2$
is strictly below $28e/36$, its direct-access value.

\begin{center}
\small
\begin{tabular}{lrrrrr}
\toprule
Network & $|P|$ & $m$ & $t^*(1/10)$ & $t^*(3/10)$ & $t^*(1)$ \\
\midrule
Benguela & 2 & 27 & $1/3780$ & $1/460$ & $1/54$ \\
Broadstone Stream & 28 & 9 & $1/20$ & $3/20$ & $1/2$ \\
Chesapeake Bay & 5 & 28 & $301/568440$ & $2781/668680$ & $1/27$ \\
Millstream-c4 & 32 & 33 & $1/60$ & $1/20$ & $1/6$ \\
Millstream-d4 & 31 & 21 & $1/60$ & $1/20$ & $1/6$ \\
Skipwith Pond & 3 & 34 & $1/6720$ & $3/2720$ & $1/132$ \\
TL84 & 31 & 25 & $5/632$ & $21/520$ & $7/52$ \\
TL86 & 35 & 22 & $29/2680$ & $7/160$ & $7/48$ \\
Ythan Estuary & 4 & 88 & $1/6640$ & $27/18560$ & $1/144$ \\
Old Lodge & 12 & 11 & $3/290$ & $27/470$ & $3/11$ \\
Afon Hafren & 10 & 15 & $1/204$ & $9/292$ & $1/6$ \\
Broadstone & 8 & 17 & $1/220$ & $1/40$ & $2/17$ \\
Dargall Lane & 9 & 12 & $3/640$ & $81/2560$ & $3/16$ \\
Mosedal Beck & 10 & 11 & $1/152$ & $1/24$ & $5/22$ \\
Duddon Pike Beck & 13 & 22 & $13/2680$ & $117/4040$ & $13/88$ \\
Allt a'Mharcaidh & 14 & 26 & $7/1600$ & $21/800$ & $7/52$ \\
Hardknott Gill & 15 & 29 & $3/736$ & $27/1088$ & $15/116$ \\
Bere Stream & 27 & 39 & $13/2040$ & $117/3320$ & $1/6$ \\
Mill Stream & 33 & 54 & $11/3240$ & $891/31480$ & $11/72$ \\
\bottomrule
\end{tabular}
\end{center}

Here $t^*(e)$ denotes a production cost. The last ten rows use the
\texttt{pHWebs} collection. The two Broadstone entries refer to
different records. For each row and efficiency,
\texttt{anc/results/production.csv} also reports the abundance
limits for joint, separate (smallest individual) and direct-access
targets in the columns \texttt{floor}, \texttt{separate} and
\texttt{complete}, respectively.

For all 57 scenarios the common supremum is strictly below
$\min_{i\notin P}X_i$. Even the consumer with the smallest
individual maximum may have to share resources with others.
For instance at $e=1/10$ the Benguela map has two basal nodes and
27 consumers. The smallest individual production limit is $1/400$,
the direct-access joint limit is $1/540$, and the actual map's
joint limit is $1/3780$. At unit efficiency it reaches its
direct-access joint limit, $1/54$. By contrast the Ythan Estuary
map has a unit-efficiency limit of $1/144$, below its direct-access
limit of $1/88$. Losses in transfer alone cannot account for this
difference. Restrictions on which resources can reach which consumers
matter even at perfect conversion.

The source archive contains instructions in \texttt{anc/verify.py}.
The remaining paths are relative to \texttt{anc/}. The file
\texttt{results/\allowbreak production.jsonl} gives
rational allocations and dual prices for all cases. With common
efficiency a shortest feeding path gives a largest product.
The checker \texttt{data/production\_test.py} recomputes these
distances, tests the allocations, and verifies a matching upper
bound from nonnegative consumer prices summing to one and basal
prices dominating their efficiency-weighted values. The comparisons
use the rational costs before taking square roots.

The construction can make all links outside a forest arbitrarily
weak. These bounds therefore describe what is feasible when even
recorded interactions may have negligible strength.
The abundance unit is arbitrary. The same dimensionless target at
all consumers is a device for comparing maps. The equal-rate
assumption ignores body size and the distinction between material
pools and populations. Neither the fitted strengths of an ecosystem
nor a safe level of harvest can be inferred from these results.
A practical use of the general test would require independently
estimated rate ranges and targets in compatible units.

\paragraph{Network sources.}
We use the Cheddar records and their indexing \cite{CH}. For
Benguela see \href{https://doi.org/10.1046/j.1365-2656.1998.00224.x}{Yodzis (1998)},
for Broadstone Stream see Woodward, Speirs and Hildrew
(\emph{Adv. Ecol. Res.} 36, 2005, 85--135), and for Chesapeake Bay
see \href{https://doi.org/10.2307/1943071}{Baird and Ulanowicz (1989)}.
Millstream uses the experiments of
\href{https://www.nature.com/articles/nclimate1684}{Ledger et al.}
For Skipwith Pond see Warren (\emph{Oikos} 55, 1989, 299--311),
for Tuesday Lake (TL84 and TL86) see Jonsson, Cohen and Carpenter
(\emph{Adv. Ecol. Res.} 36, 2005, 1--84), and for Ythan Estuary
see Hall and Raffaelli (\emph{J. Anim. Ecol.} 60, 1991, 823--841)
and Emmerson and Raffaelli (ibid. 73, 2004, 399--409).
The pH collection is from
\href{https://www.sciencedirect.com/science/article/pii/B9780123813633000058}{Layer et al. (2010)}.
The package documentation lists additional sources for each file.

\section*{Research disclosure}
This work is entirely AI-generated. No human authorship or understanding is claimed.
Josh Winters accepts responsibility for the deposit. Claude Opus 5.6 and Gemini Carbon reviewed a later draft.

OpenAI Codex developed the mathematical arguments and software,
analysed the data and prepared the manuscript. Claude Opus 5.6
and Fable 5.2 reviewed the analytic sections of a draft without
running code. The numerical analysis came later. There has been
no independent human verification.

\end{document}